\documentclass[11pt,a4paper]{article}
\usepackage{amsmath,amssymb,amsthm}
\usepackage[margin=25mm]{geometry}
\usepackage[hidelinks]{hyperref}
\hypersetup{pdfauthor={Siyuan Li},pdftitle={Recovering the symbol of a stationary determinantal process on the integers}}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newcommand{\T}{\mathbb T}
\newcommand{\Z}{\mathbb Z}
\newcommand{\C}{\mathbb C}
\newcommand{\PP}{\mathbf P}
\newcommand{\ol}{\overline}
\newcommand{\dd}{\mathrm d}
\title{Recovering the symbol of a stationary\\determinantal process on the integers}
\author{Siyuan Li}
\date{}
\begin{document}
\maketitle
\begin{abstract}
The law of a stationary determinantal process on the integers
determines its measurable symbol up to translation, reflection and
null sets, answering Question~9.7 of Lyons and Steif.
We prove the corresponding principal minor theorem for all Hermitian
Toeplitz kernels whose coefficients tend to zero.
After reindexing a connected component by the integers, a rank-one
cut forces the positive-lag coefficients to form a geometric progression.
Without a cut, finite sequences of rank-one updates show that all closed
walk products are preserved together or conjugated together.
\end{abstract}

\section{The question and a matrix theorem}

Equip $\T=\mathbb R/\Z$ with Lebesgue probability measure.
For a measurable function $f:\T\to[0,1]$ write
\[
 \widehat f(n)=\int_\T f(t)e^{-2\pi i nt}\,\dd t .
\]
The law $\PP^f$ on $\{0,1\}^{\Z}$ is specified by
\[
 \PP^f\{\eta(x)=1\text{ for every }x\in F\}
  =\det[\widehat f(y-x)]_{x,y\in F}
  \qquad (F\subset\Z\text{ finite}).
\]
These probabilities determine every cylinder probability by
inclusion--exclusion.

\begin{theorem}\label{thm:law}
For measurable $f,g:\T\to[0,1]$, one has $\PP^f=\PP^g$ if and only if
there exist $s\in\T$ and $\varepsilon\in\{1,-1\}$ such that
$g(t)=f(s+\varepsilon t)$ for almost every $t$.
\end{theorem}

Lyons and Steif asked this in \cite[Question~9.7]{LS}.
Ghosh proved identification outside a possible meagre exceptional set
in the $L^\infty$ topology and recovered the value distribution for every
symbol \cite[Theorem~1.6 and Proposition~1.7]{G}.
The one- and two-point probabilities give $\widehat f(0)$ and
$|\widehat f(n)|$ for every $n$. The problem is to recover the phases
of the nonzero coefficients, even when the first several coefficients
at positive lags vanish. We allow arbitrary patterns of zeros.

\begin{theorem}\label{thm:matrix}
Let $a,b:\Z\to\C$ tend to zero at infinity, with
$a_{-n}=\ol{a_n}$ and $b_{-n}=\ol{b_n}$ for all $n$.
Suppose $A_{xy}=a_{y-x}$ and $B_{xy}=b_{y-x}$ have the same principal
minors on all finite subsets of $\Z$. There is a complex number $u$ of
modulus one such that
\[
 b_n=u^n a_n\quad\text{for all }n\in\Z,\qquad\text{or}\qquad
 b_n=u^n\ol{a_n}\quad\text{for all }n\in\Z .
\]
\end{theorem}

\begin{proof}[Deduction of Theorem~\ref{thm:law}]
The Fourier coefficients are Hermitian and tend to zero by the
Riemann--Lebesgue lemma. Write $u=e^{2\pi i v}$ in
Theorem~\ref{thm:matrix}. The two displayed sequences, with
$a_n=\widehat f(n)$, are the Fourier coefficients of
$f(v+t)$ and $f(-v-t)$ respectively. Uniqueness in $L^2(\T)$ proves
the assertion. Conversely, multiplying the coefficients by $u^n$
acts by diagonal unitary similarity on each finite matrix, and
conjugating all coefficients transposes it. Both preserve determinants.
\end{proof}

A product of entries along a closed walk is unchanged by the factors
$u^{y-x}$, since the steps sum to zero. Conversely, on a connected
support graph, equality of all such products recovers the multiplier
$u$ by comparing paths from $0$ to $1$. The difficulty is to decide
whether to conjugate \emph{all} the products at once.

Our method is related to Loewy's finite matrix theorem \cite{L} and
the cut-transpose characterization of Chatterjee, Ghosh, Gurjar and
Raj \cite[Theorem~1.1]{CGGR}. For arbitrary index sets, Mantelos
\cite[Theorem~1.1]{M} gives a reconstruction result under a condition
on disjoint two-by-two minors of both kernels. Such minors can vanish
even for elementary Toeplitz kernels. We give a direct argument that
uses a global cut condition on just one kernel, then classify the
remaining case using the order on $\Z$.

\section{A finite phase comparison}

Throughout this section and the next, $K,L$ are Hermitian kernels on a set $V$.
Let $K[F]$ denote the principal
matrix of $K$ on $F$. Say $K$ and $L$ agree in minors if their principal
determinants agree on every finite set. The minors of orders one and
two give
\begin{equation}\label{eq:mod}
 K_{ii}=L_{ii},\qquad |K_{ij}|=|L_{ij}|.
\end{equation}
For a closed walk $W=(i_0,\ldots,i_m=i_0)$ put
$K[W]=\prod_{r=0}^{m-1}K_{i_r i_{r+1}}$. We allow repeated vertices.
On three distinct vertices $i,j,k$, the determinant expansion gives
\begin{equation}\label{eq:tri}
 \operatorname{Re}(K_{ij}K_{jk}K_{ki})
 =\operatorname{Re}(L_{ij}L_{jk}L_{ki}).
\end{equation}
In view of \eqref{eq:mod}, each triangle product is preserved or
conjugated. A nonreal product determines which alternative holds,
independently of the orientation chosen for the triangle.

\begin{lemma}\label{lem:finite}
Suppose $K,L$ agree in minors on a finite set $F$. Assume that $K$ has
no zero off the diagonal and that
\begin{equation}\label{eq:generic}
 K_{ik}K_{jl}-K_{il}K_{jk}\ne0
 \qquad(i,j,k,l\in F\text{ pairwise distinct}).
\end{equation}
Then the products on all closed walks in $F$ are preserved together
or conjugated together.
\end{lemma}

\begin{proof}
We may assume $F$ nonempty. Fix a vertex $p$ and, for distinct $i,j$
different from $p$, put
\[
 z_{ij}=\frac{K_{ij}}{K_{ip}K_{pj}},\qquad
 w_{ij}=\frac{L_{ij}}{L_{ip}L_{pj}}.
\]
Then $z_{ji}=\ol{z_{ij}}$, and $w_{ij}$ is $z_{ij}$ or $\ol{z_{ij}}$
according to the triangle $pij$, since its product is $z_{ij}$
times $|K_{ip}K_{jp}|^2$.

We first rule out two nonreal triangle products with different
alternatives on triangles sharing an edge. Take $p$ to be one end
of that edge. Among the three pairs on the other vertices $i,j,k$,
assign either alternative to any real entry. Both alternatives occur.
Conjugating $L$ throughout if necessary, and relabelling, we may assume
that of
\[
 x=z_{ij},\qquad y=z_{jk},\qquad z=z_{ki}
\]
only $x$ is conjugated, that $x$ is nonreal, and that at least one
of $y,z$ is nonreal. Applying \eqref{eq:tri} to $ijk$ gives
$\operatorname{Re}(xyz)=\operatorname{Re}(\ol x yz)$, so $yz$ is real.

The determinant on $p,i,j,k$ also gives
\[
 \operatorname{Re}(xy+yz+zx)
 =\operatorname{Re}(\ol x y+yz+z\ol x).
\]
Indeed, all terms other than four-cycles agree after grouping opposite
orientations by \eqref{eq:mod} and \eqref{eq:tri}. The three remaining
pairs contribute $-2|K_{ip}K_{jp}K_{kp}|^2$ times the real part
displayed on the left, and likewise for $L$.
It follows that $y+z$ is real. As $y,z$ are roots of a real quadratic
and one is nonreal, $y=\ol z$. Thus $z_{jk}=z_{ik}$, contradicting
\eqref{eq:generic} on rows $i,j$ and columns $p,k$.

Now hold $p$ fixed. If nonreal $z_{ij}$ and $z_{kl}$ have opposite
alternatives, the two pairs must be disjoint. Each of the four entries
between $\{i,j\}$ and $\{k,l\}$ must be real by the result just proved.
Consequently the products on $ijk$ and $ikl$ are nonreal and have
opposite alternatives, since they are
$z_{ij}z_{jk}z_{ki}$ and $z_{ik}z_{kl}z_{li}$ up to positive
factors common to both kernels. This contradicts the shared edge $ik$.

After possibly conjugating $L$, we have $w_{ij}=z_{ij}$ for every pair.
With $d_p=1$ and $d_i=L_{pi}/K_{pi}$ this gives
$L_{ij}=\ol{d_i}K_{ij}d_j$ everywhere by \eqref{eq:mod}.
The factors telescope.
\end{proof}

\section{Removing local degeneracies}

For a Hermitian kernel $K$ on $V$, call $X\sqcup Y=V$ a \emph{cut}
if both parts have at least two vertices and every two-by-two minor of
$K[X,Y]$ vanishes. We call $K$ connected if its nonzero off-diagonal
entries form a connected graph. No boundedness assumption is used
in this section.

A finite restriction can have a cut even when the full kernel has
none. We therefore modify the kernels before restricting them, using
vertices outside the finite set if necessary. For $v\in V$ and
$t\in\mathbb R$ use the update
\begin{equation}\label{eq:update}
 K'_{xy}=K_{xy}-tK_{xv}K_{vy},\qquad 1-tK_{vv}\ne0 .
\end{equation}
This preserves Hermitian symmetry. For a finite set $F$,
\begin{equation}\label{eq:det}
 \det K'[F]=(1-tK_{vv})\det K[F]+
 \begin{cases}
 t\det K[F\cup\{v\}],&v\notin F,\\
 0,&v\in F .
 \end{cases}
\end{equation}
For $v\in F$, subtracting multiples of column $v$ from the other
columns and then scaling that column proves the formula.
For $v\notin F$, expand
\[
 \det\begin{pmatrix}K[F]&K[F,\{v\}]\\
 tK[\{v\},F]&1\end{pmatrix}
\]
first by eliminating the last column above the bottom entry, then
by linearity in the last row. Thus paired updates with the same
$v,t$ preserve agreement in minors.

For any partition $V=X\sqcup Y$ with $v\in X$, the update on the
cross block subtracts $tK_{xv}$ times row $v$ from row $x$ for all
$x\in X$. These operations together are invertible since row $v$
is scaled by $1-tK_{vv}$. The corresponding column statement holds
if $v\in Y$. Thus the cross block is zero, or has rank at most one,
exactly when the updated block has the respective property, even
for infinite sets. In particular connectivity and the absence of
cuts are preserved.

\begin{lemma}\label{lem:regularize}
Suppose $K$ is connected and has no cut, and $L$ agrees with $K$ in
minors. Fix a finite $F\subset V$ and finitely many polynomials in
entries of $K,L$ and their conjugates whose values are nonzero.
There is a finite sequence of paired updates after which all these
values are still nonzero and the updated $K$ on $F$ satisfies both
nonvanishing hypotheses of Lemma~\ref{lem:finite}.
\end{lemma}

\begin{proof}
At each step we can preserve finitely many strict nonvanishings
by taking $t$ sufficiently small. Each newly secured entry or minor
can therefore be retained in subsequent steps.

First make a given off-diagonal entry nonzero. Take a simple path
between its endpoints in the support graph. For three consecutive
vertices $x,v,y$ the update replaces $K_{xy}$ by
$K_{xy}-tK_{xv}K_{vy}$, which is nonzero for all but at most one $t$.
Keep the remaining edges nonzero and shorten the path by one.
Repeating achieves the claim, and we do this for every pair in $F$.

To handle rows $i,j$ and columns $k,l$ in \eqref{eq:generic}, retain
$D=K_{ik}\ne0$ as a nonvanishing constraint, allowing its value to vary.
On $U=V\setminus\{i,k\}$ use the auxiliary matrix
\[
 H_{xy}=K_{xy}-K_{xk}K_{iy}/D .
\]
Thus $D H_{xy}$ is the minor on ordered rows $i,x$ and columns
$k,y$. The directed graph of nonzero entries of $H$ is strongly
connected. Otherwise
the vertices reachable from some vertex form a nonempty proper subset
$R$ of $U$ with $H[R,U\setminus R]=0$. This gives a cut with sides
$\{i\}\cup R$ and $\{k\}\cup(U\setminus R)$, since the cross block
has entries $K_{xk}K_{iy}/D$.

We need to make $H_{jl}$ nonzero. For $v\in U$, substitution of
\eqref{eq:update} gives
\[
 D'=D-tK_{iv}K_{vk},\qquad
 H'_{xy}=H_{xy}-\frac{tD}{D'}H_{xv}H_{vy}.
\]
Take a simple directed path from $j$ to $l$ in $U$. As before, we can
shorten this path one step at a time. The coefficient $tD/D'$ is
nonconstant near zero, and the remaining path entries stay nonzero by
continuity. After finitely many updates the required minor is nonzero.
There are only finitely many minors to treat.
\end{proof}

\begin{proposition}\label{prop:uncut}
Let $K,L$ be Hermitian kernels that agree in minors. If $K$ is
connected and has no cut, then either $L[W]=K[W]$ for every closed
walk $W$, or $L[W]=\ol{K[W]}$ for every such walk.
\end{proposition}
\begin{proof}
Otherwise there are two finite closed walks $W_1,W_2$ with
\[
 L[W_1]-K[W_1]\ne0,\qquad L[W_2]-\ol{K[W_2]}\ne0 .
\]
Apply Lemma~\ref{lem:regularize} to the union of their vertices,
preserving precisely these two inequalities. Lemma~\ref{lem:finite}
on that finite set now contradicts one of them.
\end{proof}

\section{Cuts on the integer line}

\begin{lemma}\label{lem:cut}
Let $K_{xy}=a_{y-x}$ be a connected Hermitian kernel on $\Z$ with
$a_n\to0$ as $|n|\to\infty$. If $K$ has a cut, its two parts are
half-lines, $a_1\ne0$, and there is a $q\in\C$ with $|q|<1$ such that
\[
 a_n=a_1q^{n-1}\qquad(n\ge1).
\]
\end{lemma}
\begin{proof}
Colour the two parts of a cut red and blue. For any fixed nonzero
step $s$ with $a_s\ne0$, two red-to-blue steps
$x\to x+s$ and $x+d\to x+d+s$, with $d>0$, give
\begin{equation}\label{eq:cross}
 a_s^2=a_{s+d}a_{s-d}.
\end{equation}
There are only finitely many such steps since the right side tends
to zero as $d\to\infty$. The same holds for blue-to-red steps.
Take a finite path in the support graph from $0$ to $1$.
Only finitely many translates of this path can change colour.
Hence each tail of $\Z$ is eventually monochromatic.

Choose the largest positive $h$ at which
$M=\max_{n\ge1}|a_n|$ is attained. This exists and $M>0$ by decay
and connectivity. For $s=h$, \eqref{eq:cross} is impossible since
$|a_{h+d}|<M$ and $|a_{h-d}|\le M$ (the case $d=h$ would give a
vertex of both colours). Thus at most one red-to-blue step of
length $h$ exists.

If the two tails have the same colour, the finite part has extreme
points $r<s$. Rows $r,s$ and columns $r-h,s+h$ of the cross block
give a determinant $M^2-|a_{s-r+h}|^2>0$, a contradiction.
So we may take the left tail red and the right tail blue. Every
residue class modulo $h$ contains a red-to-blue step of length $h$.
Thus $h=1$, and the unique red-to-blue step leaves no possibility
of a blue-to-red step. The cut is a pair of half-lines.

Moving the boundary to $0,1$, we use rows $-1,0$ and columns $1,n$
for $n\ge2$. Vanishing of their minor gives $a_{n+1}a_1=a_2a_n$.
This proves the formula with $q=a_2/a_1$, and decay gives $|q|<1$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:matrix}]
By \eqref{eq:mod}, $a_0=b_0$ and $|a_n|=|b_n|$ for all $n$.
If all nonzero lags vanish we are done. Otherwise the subgroup
generated by the nonzero lags in the common support is $d\Z$ for a
positive integer $d$. Restrict the matrices to $d\Z$ and reindex by
$\Z$, replacing $a_n,b_n$ by $a_{dn},b_{dn}$. The new support graph
is connected. A unit multiplier for the new sequences lifts to any of
its $d$th roots for the original sequences, since all remaining lags
vanish. We may therefore assume connectivity.

Suppose first that at least one of $A,B$ has no cut. Applying
Proposition~\ref{prop:uncut} with that kernel first, and conjugating
$a$ if necessary, we have equality of all closed walk products.
For $a_s\ne0$ put $r_s=b_s/a_s$. These numbers have modulus one and
$r_{-s}=r_s^{-1}$. Every finite sequence of supported steps with sum
zero is a closed walk starting at $0$, so its $r_s$ multiply to one.
Consequently for each integer $n$, the product along any path from
$0$ to $n$ is independent of the path, by reversing a second path.
This defines a character of $\Z$, since one can concatenate paths
after translation. It has the form $n\mapsto u^n$ and agrees with
$r_s$ on the support, as required.

Finally, if both kernels have cuts, Lemma~\ref{lem:cut} applies to
each. Multiply the two sequences independently by unit characters
to obtain $a_1=b_1=c>0$. This preserves their geometric form on
positive lags and all principal minors. The triangle on $0,1,2$
has product $c^2\ol{a_2}$ for the first kernel and $c^2\ol{b_2}$
for the second. Hence $b_2=a_2$ or $b_2=\ol{a_2}$.
The first two entries determine the entire geometric progression,
including when its ratio is zero. Hermitian symmetry determines
the negative lags. Undoing the characters proves the result.
\end{proof}

\section*{Verification}
The Lean~4 proof of Theorem~\ref{thm:matrix} is
\texttt{Dpp.toeplitz\_identification}.
For real functions that are measurable and take values in $[0,1]$
up to null sets, \texttt{Dpp.symbol\_identification} gives the equivalence
in terms of all principal minors on distinct integer sites.
The statement \texttt{Dpp.process\_identification} compares two given
probability measures on binary configurations satisfying the displayed
inclusion formulas of Section~1. It proves Theorem~\ref{thm:law}
in that setting. Existence of the determinantal measures is taken
as given.

\paragraph{AI disclosure.}
Siyuan Li set the research goals and acceptance criteria.
OpenAI Codex with GPT models developed the proofs, wrote the
manuscript and the Lean code, and conducted the internal reviews.
There has been no independent human verification.


\small
\begin{thebibliography}{5}
\raggedright
\bibitem{CGGR}
A.~Chatterjee, S.~Ghosh, R.~Gurjar and R.~Raj,
\emph{Characterizing and testing principal minor equivalence of matrices},
\href{https://arxiv.org/abs/2410.01961v1}{arXiv:2410.01961v1}.

\bibitem{G}
S.~Ghosh,
\emph{Determinantal processes and completeness of random exponentials:
the critical case},
\href{https://arxiv.org/abs/1211.2435v3}{arXiv:1211.2435v3}.

\bibitem{L}
R.~Loewy,
\emph{Principal minors and diagonal similarity of matrices},
Linear Algebra Appl. \textbf{78} (1986), 23--64.

\bibitem{LS}
R.~Lyons and J.~E.~Steif,
\emph{Stationary determinantal processes: phase multiplicity,
Bernoullicity, entropy, and domination},
Duke Math. J. \textbf{120} (2003), 515--575.
\href{https://rdlyons.pages.iu.edu/pdf/dyn.pdf}{Authors' version of 1 June 2025},
Question~9.7, p.~54.

\bibitem{M}
H.~Sapranidis Mantelos,
\emph{A structural characterization of determinantally equivalent functions},
\href{https://arxiv.org/abs/2604.03934v2}{arXiv:2604.03934v2}.
\end{thebibliography}
\end{document}